\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}
\title[Density of Riesz wavelets]{Density of Riesz Wavelets}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Density of Riesz Wavelets},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\begin{document}
\begin{abstract}
We answer Larson's question by proving that for every fixed real expansive
matrix and every fixed full-rank translation lattice, the associated
Riesz wavelets are dense in $L^2(\R^d)$.
\end{abstract}
\maketitle

\section{Introduction}
Let $A\in GL_d(\R)$ be expansive, so that every eigenvalue has modulus
greater than one, and let $\Gamma=M\Z^d$ with $M\in GL_d(\R)$. Write
$\Delta=|\det A|$, $Dg(x)=\Delta^{1/2}g(Ax)$ and $T_k g(x)=g(x-k)$.
A Riesz wavelet for $(A,\Gamma)$ is a function $g$ for which
\[
 \mathcal W(g)=\{D^jT_k g:j\in\Z,\ k\in\Gamma\}
\]
is a Riesz basis of $L^2(\R^d)$. Equivalently, synthesis
$S_g c=\sum_{j,k}c_{j,k}D^jT_k g$, initially defined for finite arrays,
extends to a bounded bijection from $\ell^2(\Z\times\Gamma)$ onto
$L^2(\R^d)$. The optimal lower and upper bounds are
$\|S_g^{-1}\|^{-2}$ and $\|S_g\|^2$.

Larson \cite{Larson} asked whether Riesz wavelets are dense in
$L^2(\R)$ for dilation by two and integer translations. See
Bownik and Rzeszotnik \cite[Problem 2.4]{BR}. Two related approximation
results illustrate the constraints. Frame generators are dense in the
dyadic setting \cite[Theorem 2.9]{BR}, where synthesis need only be onto.
Cabrelli and Molter \cite[Theorem 4.1]{CM} obtained Riesz bases by
allowing the dilation and the lattice to depend on the approximation.
Here we prescribe both operators before choosing the target.

\begin{theorem}\label{main}
Fix $A$ and $\Gamma$ as above. For every $f\in L^2(\R^d)$ and $\eps>0$
there is a Riesz wavelet $g$ for $(A,\Gamma)$ with
$\|g-f\|_2<\eps$. One may take $\wh g$ bounded and compactly supported
away from zero. If $f$ is real-valued, $g$ may be chosen real-valued.
\end{theorem}

The construction separates two roles of the generator. A function $h$
carries almost all the target, while an orthonormal wavelet $\psi$
supplies the missing directions. In coordinates defined by $S_\psi$ we obtain
\begin{equation}\label{idea}
 S_\psi^{-1}S_{h+\delta\psi}=\delta I+N,\qquad N^2=0.
\end{equation}
Thus even a very small $\delta>0$ gives an invertible operator.
The central issue is to arrange that the range of $N$ lies in its
kernel while losing little of $\wh f$. We do so by cutting out the
residues of a small piece of a wavelet set. The construction works
even when $A\Gamma$ is not contained in $\Gamma$.

Section~\ref{bounds} gives quantitative and weighted versions.
Sections~\ref{details} and~\ref{hardy} show why translation coefficients
matter for integer dilations. They allow two-level approximation of
$D\psi$, whereas dilation mixing alone leaves a gap of $\sqrt{1-2/e}$.

\section{A wavelet set adapted to a frequency window}\label{geometry}
Use the Fourier transform with kernel $e^{-2\pi i x\cdot\xi}$ and put
$B=A^{\mathsf T}$. The unitary map $U_M f(x)=|\det M|^{1/2} f(Mx)$
conjugates $D$ and $T_{Mn}$ to dilation by $M^{-1}AM$ and translation
by $n$. We therefore take $\Gamma=\Z^d$ until otherwise specified.
Write $t:\R^d\to\T^d=\R^d/\Z^d$ for reduction modulo the lattice,
with normalized Haar measure on the quotient. Sets and tilings are
understood modulo null sets.

A wavelet set $W$ tiles by integer translations and by the powers of $B$
separately \cite{DLS}. Thus $t$ identifies $W$ measure-preservingly
with $\T^d$, and the sets $B^jW$ partition frequency space.
We need control over the location of the representatives of both tilings.

\begin{lemma}\label{tile}
Given a compact set $K\subset\R^d$ and $\eta>0$, there is a symmetric
bounded wavelet set $W=U\mathbin{\dot\cup}L$ separated from zero such that
\begin{align}
 B^jU\cap K&=\varnothing\quad(j\ge0),\label{escape}\\
 |K\cap(V_-\cup t^{-1}E)|&<\eta,\qquad
 V_-=\bigcup_{q\ge1}B^{-q}W,\quad E=t(L).\label{cut}
\end{align}
Both $U$ and $L$ may be taken symmetric.
\end{lemma}

\begin{proof}
Choose $\rho(B^{-1})<c<1$, where $\rho$ is the spectral radius.
The norm $|x|_*=\sum_{n\ge0}c^{-n}|B^{-n}x|$ is equivalent to the
Euclidean norm by the spectral radius formula, and
$|B^{-1}x|_*\le c|x|_*$. Let $V$ be its open unit ball and
$H=BV\setminus V$. The nested sets $B^jV$ exhaust $\R^d$ and shrink
to zero in the opposite direction. Hence $H$ meets each nonzero
dilation orbit once. Denote the representative map by $\pi$.

Fix an integer $s\ge1$. For $p$ sufficiently large, all shells
$B^{p+j}H$ with $j\ge-s$ miss $K$. Also $B^pH$ contains an integer
translate of $Q=[-1/2,1/2)^d$, since $H$ contains an open ball and
$\|B^{-p}\|\to0$. Choose such a translate $n+Q$. With
$Q_+=\{x\in Q:x_1>0\}$, the symmetric set
\[
 I=(n+Q_+)\cup(-n-Q_+)
\]
lies in $B^pH$ and tiles by translations. On $I$ we have $\pi=B^{-p}$.

Choose $r\ge1$ with $\operatorname{diam}(H_r)<1$ for $H_r=B^{-r}H$.
Reduction modulo $\Z^d$ is injective on $H_r$. Let $J:H_r\to I$
select the congruent point. This is an injective piecewise translation
with finitely many pieces, and commutes with reflection. Define
\[
 L_0=B^{-r}(H\setminus\pi(I)),\qquad
 R_i=J(L_i),\qquad L_{i+1}=B^{-(p+r)}R_i\quad(i\ge0).
\]
The map $B^{-(p+r)}J$ takes $H_r$ injectively into
$B^{-r}\pi(I)$, disjoint from $L_0$. Its iterates on $L_0$ are
therefore pairwise disjoint, as are the $R_i$. Set
\[
 L=\bigcup_{i\ge0}L_i,\qquad U=I\setminus\bigcup_{i\ge0}R_i,\qquad W=U\cup L.
\]
All these sets are measurable and symmetric. Translation of each $L_i$
onto $R_i$ recovers $I$. For dilation, $\pi(L_0)=H\setminus\pi(I)$,
while $\pi(L_{i+1})=\pi(R_i)$. Together with $\pi(U)$ these images
partition $H$, and $\pi$ is injective on each piece. This proves both
tilings. The two shells containing $W$ are bounded and separated from zero.

Finally, $|L_i|=\Delta^{-i(p+r)}|L_0|$, so
$|E|=|L|\le\Delta^{-r}|H|/(1-\Delta^{-(p+r)})$.
Let $C_K$ count the integer translates of $Q$ meeting $K$.
The first $s$ negative dilates of $U$ miss $K$, and $|U|\le1$. Hence
\begin{equation}\label{cost}
 |K\cap(V_-\cup t^{-1}E)|
 \le \frac{\Delta^{-s}}{\Delta-1}
       +\left(\frac1{\Delta-1}+C_K\right)|L|.
\end{equation}
Choose $s$ first, then $p$ as above and finally $r$ large enough.
The choice of $p$ also gives \eqref{escape}.
\end{proof}

\section{Square-zero synthesis}\label{synthesis}
Let $F_0$ be bounded by $M_0$ and supported in a compact set $K$.
For $W$ as in Lemma~\ref{tile} define
\begin{equation}\label{edit}
 \wh\psi=\ind_W,\qquad
 \wh h=F_0\ind_{\R^d\setminus(V_-\cup t^{-1}E)}.
\end{equation}
The translation tiling gives an orthonormal basis of $L^2(W)$ consisting
of the restrictions of the integer exponentials. Since
$\wh{D^j u}(\xi)=\Delta^{-j/2}\wh u(B^{-j}\xi)$, the dilation tiling
then makes $S_\psi$ unitary. The cut in \eqref{edit} costs at most
$M_0\sqrt\eta$ in $L^2$. It eliminates all negative levels, as well
as $L$ itself. By \eqref{escape} the remaining frequencies lie in
$\bigcup_{\ell\ge1}B^\ell L$. Only finitely many of these sets meet $K$,
since $L\subset B^{-r}H$.

\begin{proposition}\label{nil}
The synthesis $S_h$ is bounded and $(S_\psi^{-1}S_h)^2=0$.
\end{proposition}
\begin{proof}
Identify the coefficient space with $L^2(\T\times\T^d)$ by sending
the coordinate vector at $(j,k)$ to $z^j e^{-2\pi i k\cdot u}$,
where we realize the first circle as $|z|=1$. Write $w(u)\in W$
for the measurable inverse to $t|_W$. For each retained level put
\[
 a_\ell(u)=\Delta^{\ell/2}\wh h(B^\ell w(u)),\qquad
 \tau_\ell(u)=t(B^\ell w(u)).
\]
Composition by $\tau_\ell$ is well defined and bounded on $L^2(\T^d)$.
Indeed, for any $v$ in that space,
\[
 \int_{\T^d}|v(\tau_\ell(u))|^2\,du
 =\Delta^{-\ell}\int_{B^\ell W}|v(t(\xi))|^2\,d\xi
 \le \Delta^{-\ell}C_{B^\ell W}\|v\|_2^2,
\]
where the cube count is finite by boundedness. In particular, null sets
have null preimages.

In these coordinates $S_\psi^{-1}S_h$ takes the form
\begin{equation}\label{operator}
 (NF)(z,u)=\sum_{\ell\ge1}z^\ell a_\ell(u)F(z,\tau_\ell(u)).
\end{equation}
To verify this formula, let $\wh h_\ell=\wh h\ind_{B^\ell W}$.
For an input indexed by $(j,k)$ we have
\[
 D^jT_kh_\ell=D^{j+\ell}T_{A^\ell k}D^{-\ell}h_\ell.
\]
The Fourier transform of the translated zeroth detail on $W$ at $w(u)$
is $a_\ell(u)e^{-2\pi i k\cdot B^\ell w(u)}$. This is the phase in
\eqref{operator}, even if $A^\ell k$ is outside the lattice, since
every real translation preserves Fourier support in $W$. The shift
of the scale index supplies the factor $z^\ell$. This proves the formula
on basis vectors, and boundedness follows from the finite sum and the
composition estimate.

If $u\notin E$, then $w(u)\in U$ and \eqref{escape} forces $a_\ell(u)=0$.
If $\tau_\ell(u)\in E$, the periodic deletion in \eqref{edit} gives the
same conclusion. Thus, with $P_E$ denoting multiplication by $\ind_E(u)$,
\[
 N=P_E N(I-P_E).
\]
This proves the assertion without any composition law for the maps
$\tau_\ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Approximate $\wh f$ within $\eps/3$ in $L^2$ by a bounded truncation
$F_0$ on a compact annulus. Choose $\eta$ so that $M_0\sqrt\eta<\eps/3$
and use \eqref{edit}. For $0<\delta<\eps/3$ set $g=h+\delta\psi$.
Proposition~\ref{nil} gives \eqref{idea} and
\[
 (\delta I+N)^{-1}=\delta^{-1}I-\delta^{-2}N.
\]
Hence $S_g$ is a bounded bijection. Since $\|\psi\|_2=1$, Plancherel's
theorem gives $\|g-f\|_2<\eps$. For real $f$, truncate by radius and
modulus. Symmetry of the sets in \eqref{edit} preserves conjugate
symmetry of the Fourier transform. Finally undo $U_M$.
\end{proof}

\section{Basis bounds and simultaneous approximation}\label{bounds}
\begin{proposition}\label{exact}
Write $\beta=\|N\|$. The optimal lower and upper Riesz bounds of
$h+\delta\psi$ are respectively
\begin{equation}\label{shear}
 L_\delta=\left(\frac{\sqrt{\beta^2+4\delta^2}-\beta}{2}\right)^2,
 \qquad
 U_\delta=\left(\frac{\sqrt{\beta^2+4\delta^2}+\beta}{2}\right)^2.
\end{equation}
If $K\subset\{a\le|\xi|_*\le b\}$ with $0<a\le b$, then
\[
 \beta\le M_0\sqrt{C_K J_K},\qquad
 J_K=1+\left\lfloor\frac{\log(b/a)}{\log(1/c)}\right\rfloor .
\]
\end{proposition}
\begin{proof}
Relative to $\ker N\oplus(\ker N)^\perp$, the only possibly nonzero
block of $N$ is the upper right block $R$, of norm $\beta$. Thus
$\|(\delta I+N)(x,y)\|^2$ is at most
$(\delta\|x\|+\beta\|y\|)^2+\delta^2\|y\|^2$.
For $\beta>0$, take unit vectors $y_i$ with $\|Ry_i\|\to\beta$ and
align the first component with $Ry_i$. Scaling the components in the
proportions of a nonnegative maximizing vector of the scalar matrix
$\left(\begin{smallmatrix}\delta&\beta\\0&\delta\end{smallmatrix}\right)$
gives equality in the supremum. Its largest singular value is
$(\sqrt{\beta^2+4\delta^2}+\beta)/2$. Applying the same computation
to the inverse gives \eqref{shear}. The case $\beta=0$ is immediate.

For each $u$ the active indices in \eqref{operator} number at most $J_K$,
since the adapted norm grows by at least $1/c$ at each step. For fixed
$z$, a change of variables and disjointness of the dilated tiles give
\begin{align*}
 \sum_\ell\int_{\T^d}|a_\ell(u)F(z,\tau_\ell(u))|^2\,du
 &=\int_K|\wh h(\xi)|^2 |F(z,t(\xi))|^2\,d\xi\\
 &\le M_0^2 C_K\|F(z,\cdot)\|_2^2 .
\end{align*}
Apply Cauchy--Schwarz to the active terms and integrate in $z$.
\end{proof}

For a fixed nonzero target with bounded Fourier transform on a compact
annulus and zero elsewhere, take $F_0=\wh f$, $\delta=\eps/3$ and
$\|h-f\|_2<\eps/3$. Then $\beta\ge\|h\|_2$ by testing the coordinate
$(0,0)$. Consequently $U_\delta\asymp1$ and
$L_\delta=\delta^4/U_\delta\asymp\eps^4$ as $\eps\downarrow0$.
These orders describe this construction. Optimal rates over all
approximating wavelets are a separate question.

\begin{theorem}\label{weighted}
Let $w_i\ge0$ be locally integrable weights and $1\le p_i<\infty$
for a finite or countable family of indices. For every measurable
$F$, finite almost everywhere, with $\int |F|^{p_i}w_i<\infty$ for all
$i$, there are Riesz wavelets $g_n$ for the prescribed pair $(A,\Gamma)$
such that
\[
 \|\wh g_n-F\|_{L^{p_i}(w_i)}\longrightarrow0\quad\text{for every }i.
\]
Each $\wh g_n$ is bounded with compact support away from zero.
Conjugate-symmetric $F$ admits real-valued approximants.
\end{theorem}
\begin{proof}
First work with $\Z^d$ and finitely many norms. Truncation by modulus
and to a compact annulus approximates $F$ simultaneously by $F_0$,
by dominated convergence. Absolute continuity of the integrals of
$|F_0|^{p_i}w_i$ makes the loss in \eqref{edit} arbitrarily small
once $\eta$ is sufficiently small. After fixing $W$, choose $\delta>0$
so that all $\delta(\int_W w_i)^{1/p_i}$ are small. Proposition~\ref{nil}
still applies. For a countable family use error $1/n$ in the first $n$
norms. The symmetry argument is unchanged.

For $\Gamma=M\Z^d$ apply the result to
$|\det M|^{-1/2}F(M^{-\mathsf T}\xi)$ with weights
$w_i(M^{-\mathsf T}\xi)$ and dilation $M^{-1}AM$. Undoing $U_M$
multiplies each error by the fixed factor $|\det M|^{1/2-1/p_i}$.
\end{proof}

Taking $p=2$ and $w(\xi)=(1+|\xi|^2)^s$ gives density in $H^s(\R^d)$
for every real $s$. For $f\in\bigcap_{n\ge0}H^n$ one sequence converges
in every real Sobolev order by comparison of weights. Each approximant
is smooth with all derivatives vanishing at infinity, since every
polynomial multiple of its Fourier transform is integrable.

\section{Approximation within nonnegative detail levels}\label{details}
For the rest of the paper assume $A$ is an expansive integer matrix,
$\Gamma=\Z^d$, and $\psi_1,\dots,\psi_m$ together generate an
orthonormal affine basis. Let $V_j$ be the closed span of
$D^jT_k\psi_\alpha$ over all $k,\alpha$ and let
$\mathcal H_+=\bigoplus_{j\ge0}V_j$. We now keep this decomposition
fixed. The following result permits arbitrary translation coefficients
within each detail.

\begin{theorem}\label{positive}
In $\mathcal H_+^m$ the tuples generating Riesz bases of all of
$L^2(\R^d)$ are dense. For targets in $(V_0\oplus\cdots\oplus V_l)^m$
one can keep the approximants in those same levels.
\end{theorem}
\begin{proof}
Truncate to finitely many levels. Write target $\beta$ as
$\sum_{j=0}^l\sum_{\alpha,k} c_{j,k,\alpha\beta}D^jT_k\psi_\alpha$,
and let $a_j(u)=\sum_k c_{j,k}e^{-2\pi i k\cdot u}$ be the mask
with columns indexed by $\beta$. The squared tuple norm
is $\sum_j\int\|a_j\|_F^2$, where the subscript denotes Frobenius norm.
For bounded masks the synthesis in the reference basis, after Fourier
transformation of both indices as in Proposition~\ref{nil}, is
\[
 \mathcal L_a F(z,u)=\sum_{j=0}^l z^j a_j(u)F(z,\tau^j u),
 \qquad \tau u=B u\bmod\Z^d.
\]
Indeed an input at $(i,k)$ sends the coefficient at $(j,n)$ to
$(i+j,A^j k+n)$. Integrality makes this a lattice index.

The map $\tau$ preserves Haar measure, as is seen by testing characters,
and is ergodic. In fact an invariant $L^2$ function has Fourier support
in $\bigcap_{j\ge0}A^j\Z^d=\{0\}$, since $A^{-j}k\to0$. In particular
the composition operators above are isometries.

Approximate $a_0$ in $L^2$ by a simple matrix function $b_0$ with
invertible values, using density of invertible matrices in finite
dimensions. Both $b_0$ and its inverse are bounded. This settles $l=0$.
For $l\ge1$, first approximate all positive masks by bounded ones.
We will erase them on a common set of arbitrarily small measure.

Given $\eta>0$, choose a symmetric set $C$ of measure strictly between
zero and $\eta/(2l)$. By ergodicity almost every orbit hits $C$,
since the union of its inverse iterates is invariant modulo null sets
and has positive measure. Choose $q$ so that the set missing $C$ at
times $0,\ldots,q-1$ has measure less than $\eta/(2l)$ and add that
set to $C$ to obtain $C'$. Every orbit hits $C'$ within these $q$ times.
Put $E'=\bigcup_{i=0}^{l-1}\tau^{-i}C'$. Then $|E'|<\eta$.
Applying the hitting property at time $l$ gives a hit at some
$s\in[l,l+q-1]$, so all times $s-l+1,\ldots,s$ lie in $E'$ along
that orbit.

Let $b_j$ for $j>0$ be the bounded approximations set equal to zero
on $E'$. The additional squared error tends to zero with $\eta$.
Factor $\mathcal L_b=M_{b_0}(I+R)$, where $R$ has only positive
terms with masks $b_0^{-1}b_j$. In a term of $R^{l+q+1}$ the masks
are evaluated at successive partial sums starting at zero, with jumps
between $1$ and $l$. These times must meet the block of $l$ consecutive
times just constructed. Hence every product vanishes. The finite
geometric series in $-R$ inverts $I+R$, proving the theorem.
\end{proof}

For a real reference basis and real targets the masks satisfy
$a_j(-u)=\overline{a_j(u)}$. Approximate on one half of the torus
and extend by reflection and conjugation, ignoring the finite fixed
point set. The symmetric deletion above preserves this property.
In particular for $m=1$ the target $D\psi_1$ can be approximated by
taking $b_0=\delta$ and $b_1=\ind_{(E')^c}$. The squared error is
$\delta^2+|E'|$. The dependence of $b_1$ on $u$ is essential here.

\section{One-sided dilation mixing}\label{hardy}
We next allow only the translate at zero when forming each generator.
For $P(z)=\sum_{j\ge0}P_j z^j\in H^2(\D)^{m\times n}$ put
\[
 g_\beta(P)=\sum_{j\ge0}\sum_{\alpha=1}^m
 (P_j)_{\alpha\beta}D^j\psi_\alpha,\qquad 1\le\beta\le n.
\]
This is an isometry for the coefficient norm
$\|P\|_2^2=\sum_j\|P_j\|_F^2$ and the product $L^2$ norm.
All closures and completions below are within this class.
A frame means bounded surjective synthesis. A Parseval frame has
isometric analysis.

\subsection{Chains and multipliers}
\begin{theorem}\label{criterion}
The tuple $g(P)$ generates a frame precisely when $P\in H^\infty$
and, for some $\lambda>0$,
\begin{equation}\label{row}
 P(z)P(z)^*\ge\lambda I_m\qquad(z\in\D).
\end{equation}
For $n=m$ this is equivalent to generating a Riesz basis, or to
$P,P^{-1}\in H^\infty$. Its optimal Riesz bounds are then
$\|P^{-1}\|_\infty^{-2}$ and $\|P\|_\infty^2$, with operator norms
on the fibers.
\end{theorem}
\begin{proof}
In the reference basis, synthesis sends the vector at $(i,k,\beta)$ to
$\sum_{j,\alpha}(P_j)_{\alpha\beta}e_{i+j,A^j k,\alpha}$.
The map $(i,k)\mapsto(i+1,Ak)$ has one bilateral chain, $k=0$.
For $k\ne0$ there is a largest $v$ with $k\in A^v\Z^d$, by expansivity.
The corresponding chain starts at $(i-v,A^{-v}k)$ and is unilateral.
Such chains exist since $|\det A|>1$.

Identifying the chain coordinates with monomials gives multiplication
by $P$ on vector Hardy spaces for each unilateral chain and by its
boundary values on the bilateral $L^2$ chain. Initially this identity
holds on polynomials. For the Hardy kernel $K_z(\zeta)=(1-\bar z\zeta)^{-1}$
the adjoint of a bounded multiplier satisfies
$M_P^*(K_z v)=K_z P(z)^*v$. Testing here proves the necessity of
boundedness of $P$ and of \eqref{row} for a frame, since the adjoint
of surjective synthesis is bounded below. Conversely the boundary
integral gives the upper norm $\|P\|_\infty$, sharp by the same test.

Under \eqref{row}, $n\ge m$. The maximal minors $p_I=\det(PE_I)$,
with $E_I$ the coordinate inclusions, satisfy
$\sum_I|p_I|^2=\det(PP^*)\ge\lambda^m$ by Cauchy--Binet.
Carleson's corona theorem \cite{Carleson} gives bounded analytic
$b_I$ with $\sum_I b_Ip_I=1$. Thus
$\sum_I b_I E_I\operatorname{adj}(PE_I)$ is a bounded analytic
right inverse acting on every chain. In the square case the inverse
is unique, and applying the multiplier norm identity to it gives
the lower bound stated above.
\end{proof}

\subsection{Closure and completion}
\begin{theorem}\label{closure}
For $n=m$ the closure of Riesz generators in coefficient space is
\[
 \{P:\det P\equiv0\}\ \cup\
 \{P:\det P(z)\ne0\text{ for every }z\in\D\}.
\]
For $n>m$ frame generators are dense in the entire coefficient space.
Both conclusions hold with polynomial approximants.
\end{theorem}
\begin{proof}
Convergence in $H^2$ implies locally uniform convergence by
Cauchy--Schwarz. Hurwitz's theorem applied to the determinants gives
necessity in the square case. For sufficiency replace $P$ by
$P_r(z)=P(rz)$, $0<r<1$, which tends to $P$ in $H^2$. A zero-free
determinant on $\D$ now gives invertibility on $\overline\D$.

For the remaining cases let $\mathcal R$ be the ring of holomorphic
germs along $\overline\D$. This is Euclidean with size given by the
number of zeros on the closed disk, counted with multiplicity. Indeed
a nonzero divisor $b$ is a unit times the polynomial of these zeros.
For any dividend $a$, Hermite interpolation gives a polynomial $p$
of degree less than that count matching the required jets of $a$.
Then $(a-p)/b$ is holomorphic near the disk and the nonzero remainder,
if any, has smaller size. For a unit take zero remainder.
Smith reduction over this ring gives $P_r=U D_0 V$ with $U,V$
invertible over $\mathcal R$ and $D_0$ rectangular diagonal.

If $n=m$ and $\det P\equiv0$, at least one diagonal entry vanishes
identically. Add $\epsilon C$ to $D_0$, where $C$ is the cyclic
permutation matrix with ones at $(i,i+1)$ modulo $m$. Only the
diagonal and the full cycle can contribute to the determinant, giving
$(-1)^{m-1}\epsilon^m$ for $\epsilon\ne0$, also valid for $m=1$.
If $n>m$, instead add $\epsilon$ at $(i,i+1)$ for $1\le i\le m$.
Columns $2,\ldots,m+1$ then have determinant $\epsilon^m$.
Multiplication back by $U,V$ preserves full row rank. For fixed $r$
the error tends to zero with $\epsilon$. Finally Taylor truncation
preserves full row rank for sufficiently accurate uniform approximation
on the closed disk. Apply Theorem~\ref{criterion} and let $r\uparrow1$.
\end{proof}

For example, $1-2z$ cannot be approximated in the scalar class, but
$\operatorname{diag}(1-2z,0)$ is a limit of invertible matrices with
both off-diagonal entries equal to $\epsilon$ and determinant $-\epsilon^2$.

\begin{proposition}\label{complete}
For $P$ holomorphic near $\overline\D$, the minimum number of columns
that must be appended, keeping $P$ fixed, to generate a frame is
\[
 \max_{|z|\le1}\bigl(m-\rank P(z)\bigr).
\]
These columns may be polynomials of arbitrarily small total norm.
For a Parseval completion of any $P$ it is necessary and sufficient
that $P$ be constant with $PP^*\le I_m$. The minimum is then
$\rank(I_m-PP^*)$.
\end{proposition}
\begin{proof}
If $p$ added columns are insufficient at $z_0$ by the rank count,
then for each $z\in\D$ a unit row annihilates $[P(z_0),Q(z)]$,
where $Q$ denotes the added columns. Applied to $[P(z),Q(z)]$ its
norm is at most $\|P(z)-P(z_0)\|$, contradicting \eqref{row} as
$z\to z_0$. This includes boundary points without evaluating $Q$ there.

Write $P=UD_0V$ in Smith form with successive invariant factors
dividing the next. If $u$ are units, the minimum rank is $u$.
Indeed a zero of the first nonunit factor annihilates all later
factors, and if all nonzero factors are units the rank is constant.
Append $\epsilon U[e_{u+1},\ldots,e_m]$ to obtain full row rank
on the closed disk. Approximate just these columns uniformly by
polynomials, taking $\epsilon$ small first.

For Parseval synthesis, the kernel test in Theorem~\ref{criterion}
gives $[P,Q][P,Q]^*=I_m$ throughout $\D$. Each row has constant
squared norm. Applying the Laplacian gives four times the sum of
squared moduli of the entry derivatives, so every entry is constant.
Conversely a constant coisometry works on every chain. Factoring
$I_m-PP^*=QQ^*$ gives the asserted minimum by the spectral theorem.
\end{proof}

The constructions also work for real coefficients. Conjugate zeros
and jets give real Hermite remainders, so the same Euclidean reduction
works in the real-symmetric ring. The perturbations can be taken real.
Frame inequalities for real systems agree with those of their
complexifications.

\subsection{The scalar distance}
For $m=n=1$ write $\psi=\psi_1$ and let $\mathcal A_\psi$ denote the
Riesz wavelets of the form $g(P)$. Define
\[
 C_j=\sup\{|[z^j]f|: f\in H^2,\ \|f\|_2\le1,\ f(z)\ne0\ (z\in\D)\}.
\]
This is the nonvanishing coefficient problem associated with
Hummel, Scheinberg and Zalcman \cite{HSZ}. We include the first
coefficient argument to make the distance computation self-contained
apart from standard Hardy factorization.

\begin{corollary}
For every $j\ge1$,
\[
 \dist(D^j\psi,\mathcal A_\psi)=\sqrt{1-C_j^2}>0,\qquad
 \dist(D\psi,\mathcal A_\psi)=\sqrt{1-2/e}.
\]
\end{corollary}
\begin{proof}
The supremum is positive by testing $(1+z^j)/\sqrt2$.
A maximizing sequence with positive $j$th coefficient has a weakly
converging subsequence in the unit ball. The convergence is locally
uniform by the uniform geometric bound on the Taylor tails. Hurwitz's
theorem gives a zero-free limit since its $j$th coefficient is positive.
It has unit norm by rescaling. Thus $C_j<1$, since equality would
force a multiple of $z^j$. By Theorem~\ref{closure} and the coefficient
isometry the squared distance is the minimum over $b\ge0$ of
$1+b^2-2bC_j$, as asserted.

For $j=1$ write an extremizer as $f=\sum a_kz^k$, with $a_1>0$.
For $k\ge1$ vary $f$ through $f\exp(t\lambda z^k)$, with $t$ real
and $\lambda\in\C$, dividing by its $H^2$ norm. At $t=0$ the
derivative of the norm is $\Re(\lambda m_k)$, where
$m_k=\int_{\T}z^k|f|^2\,d\sigma$ and $\sigma$ is normalized arc
measure. Boundedness of the exponential for small $t$ justifies
differentiation. The numerator's first coefficient has derivative
$\lambda a_0$ for $k=1$ and zero otherwise. Stationarity for every
$\lambda$ gives $m_1=a_0/a_1$ and $m_k=0$ for $k\ge2$. Thus
\[
 |f(z)|^2=1+2\Re(m_1\bar z)\quad\text{a.e. on }\T.
\]
In particular $0<|m_1|\le1/2$. Choose $A_0\ge B_0>0$ with
$A_0^2+B_0^2=1$, $A_0B_0=|m_1|$ and a phase $\omega$ so that
$A_0+B_0\omega z$ has this squared modulus. This linear polynomial
is outer, including when its zero lies on the circle. Inner--outer
factorization gives $f=I(A_0+B_0\omega z)$ with $I$ zero-free inner.

Put $a=-\log|I(0)|$. The half-plane Schwarz lemma for $-\log I$
gives $|I'(0)|\le2ae^{-a}$, with constant $I$ if $a=0$.
Consequently
\[
 \frac{e^{-a}}{B_0}=\frac{|a_0|}{|m_1|}=a_1
 \le e^{-a}(B_0+2aA_0).
\]
It follows that $2a\ge s=A_0/B_0\ge1$. Hence
$a_1\le\sqrt{1+s^2}\exp(-s/2)\le\sqrt{2/e}$, since the logarithmic
derivative is $-(s-1)^2/(2(1+s^2))$. Equality holds for
\[
 f_*(z)=\frac{1+z}{\sqrt2}
 \exp\left(-\frac{1-z}{2(1+z)}\right).
\]
The exponential is inner with value and derivative $e^{-1/2}$ at
zero. Thus $f_*$ has unit norm and first coefficient $\sqrt{2/e}$.
Radial contractions of $\sqrt{2/e}\,f_*$ give admissible approximants
to the nearest point in the closure, also with real coefficients.
\end{proof}

The gap measures the effect of suppressing all nonzero translates
when forming the generator. The two-level construction following
Theorem~\ref{positive} removes that restriction while retaining the
same reference wavelet and the same lattice.

\section*{AI use and author responsibility}
AI was used in developing and checking the mathematical arguments.
OpenAI Codex drafted the English manuscript from the research notes
and prepared the LaTeX source.
The authors take full responsibility for the content of this paper.

\end{document}